\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[letterpaper,textwidth=400pt,textheight=650pt,centering]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={On a hereditarily collectionwise normal para-Lindel\"of screenable Dowker space},
  pdfsubject={General topology and set-theoretic topology}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=2pt}
\newtheorem*{question}{Problem}
\newtheorem{problem}{Problem}
\newtheorem*{mainthm}{Main Theorem}
\newtheorem*{criterion}{Proposition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{completeness}[theorem]{Completeness Lemma}
\newtheorem{reflection}[theorem]{Reflection Lemma}
\newtheorem{mainlemma}[theorem]{Homogeneity Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\cc}{\mathfrak c}
\newcommand{\fin}[1]{[#1]^{<\omega}}
\newcommand{\ct}[1]{[#1]^{\le\omega}}
\newcommand{\VV}{\mathcal V}
\newcommand{\down}[1]{#1\mathord{\downarrow}}
\newcommand{\rest}{\mathbin{\upharpoonright}}
\DeclareMathOperator{\dom}{dom}
\title[A para-Lindel\"of screenable Dowker space]%
{On a hereditarily collectionwise normal\\
para-Lindel\"of screenable Dowker space}
\author{Hinata Sugawara}
\date{December 30, 2026}
\begin{document}
\begin{abstract}
We construct in ZFC a hereditarily collectionwise normal, $\sigma$-relatively discrete, hereditarily para-Lindel\"of, hereditarily screenable Dowker space of cardinality continuum. This answers the following questions affirmatively. Is there a collectionwise normal para-Lindel\"of Dowker space (Balogh \cite[\S7, Question~1]{B01})? Is there in ZFC a collectionwise normal screenable Dowker space, and is there a hereditarily normal screenable Dowker space, even a $\sigma$-relatively discrete one (Nyikos \cite[\S7, Problems~5 and~8]{NyS})? Is there a normal screenable para-Lindel\"of space which is not paracompact (Navy \cite[\S6.2, Question~4, first part]{Navy}, Watson \cite[\S7, Problem~43]{W})?
The first answer gives a negative answer to the question of Fleissner and Reed \cite[\S5, Question~2]{FR} whether every collectionwise normal para-Lindel\"of space is paracompact and refutes a conjecture of M.~E. Rudin \cite[Conjecture~8]{Ru}.\end{abstract}
\maketitle

\section*{Introduction}

We shall be concerned with four questions.

1. In 1977 Fleissner and Reed \cite[\S5, Question~2]{FR} asked, in particular, the following question.

\begin{problem}
Is every collectionwise normal para-Lindel\"of space paracompact?
\end{problem}

A space $X$ is called \emph{para-Lindel\"of} if every open cover of $X$ has a locally countable open refinement. A collection is locally countable if each point has a neighborhood meeting at most countably many members of the collection.
A $T_1$ space is \emph{collectionwise normal} if every discrete collection $\langle F_i\rangle_{i\in I}$ of closed sets has a pairwise disjoint open expansion $\langle G_i\rangle_{i\in I}$, i.e., $F_i\subseteq G_i$ for every $i\in I$.

Navy \cite{Navy} constructed a normal para-Lindel\"of space which is not paracompact. Her space is not collectionwise normal.
Problem~1 was asked again in \cite[\S6.2, Question~3]{Navy} and \cite[\S7, Problem~41]{W}.
M.~E. Rudin \cite[Conjecture~8]{Ru} conjectured that the answer is yes (see also \cite[Conjecture~8]{GN}).

2. At the end of his paper on Dowker spaces Balogh \cite[\S7, Question~1]{B01} asked

\begin{problem}
Is there a collectionwise normal para-Lindel\"of Dowker space?
\end{problem}

A space is \emph{countably paracompact} if every countable open cover has a locally finite open refinement. A \emph{Dowker space} is a normal $T_1$ space which is not countably paracompact. Equivalently, a normal $T_1$ space $X$ is a Dowker space if and only if $X\times[0,1]$ is not normal \cite[Theorem~4]{D}.

Balogh constructed a hereditarily normal $\sigma$-relatively discrete Dowker space \cite[Theorem~1.1]{B96}, a normal screenable nonparacompact space \cite[Theorem~I]{B98} and a hereditarily collectionwise normal, hereditarily meta-Lindel\"of Dowker space \cite[Main Theorem]{B01}.
Li \cite[Theorem~1.1]{Li} constructed a para-Lindel\"of Dowker space. This answered Question~2 of \cite[\S7]{B01}, Problem~40 of \cite[\S7]{W} and Problem~16 of \cite{Sz}.

3. A space is \emph{screenable} if every open cover has an open refinement which is a countable union of pairwise disjoint collections. A countable union of discrete subspaces is called a \emph{$\sigma$-relatively discrete} space. Nyikos \cite[\S7, Problems~5 and~8]{NyS} asked

\begin{problem}
Is there a collectionwise normal screenable Dowker space in $\mathsf{ZFC}$? Is there a hereditarily normal screenable Dowker space? Can it be $\sigma$-relatively discrete?
\end{problem}

In the first of these Nyikos asked for a nonparacompact space instead of a Dowker space. The two versions are equivalent, since by a theorem of Nagami every normal screenable countably paracompact space is paracompact (see \cite[p.~313]{Ru83}).

4. Navy \cite[\S6.2, Question~4, first part]{Navy} and Watson \cite[\S7, Problem~43]{W} asked, in equivalent forms,

\begin{problem}
Is there a normal screenable para-Lindel\"of space which is not paracompact?
\end{problem}

We shall answer Problem~1 in the negative and Problems~2, 3 and~4 in the affirmative. A single example serves for all of them.

\begin{mainthm}\label{main}
In $\mathsf{ZFC}$ there is a hereditarily collectionwise normal, $\sigma$-relatively discrete, hereditarily para-Lindel\"of, hereditarily screenable Dowker space $X$ of cardinality $\cc=2^{\aleph_0}$.
\end{mainthm}

We follow the Balogh construction \cite{B01,B03}. In Sections~1 and~2 we construct $X$ and verify its positive properties. The difficulty is to keep $X$ from being countably paracompact. For this we use complete neighborhoods as in \cite[\S3]{B01} (see also \cite[Proposition~4.2]{K22}) and a reflection argument.
In \cite{B01} it sufficed to make the refinements point-countable. Here we have to take care of all the members of a refinement which meet a neighborhood of a point. The effect of this on the reflection argument will become apparent in Sections~4 and~5. Compare also \cite[Lemmas~2.2, 3.4 and~3.5]{Li}.

Our construction was found independently of that of Li. The latter adapts the construction of \cite{B96}, whereas ours is based on \cite{B01}.

We identify cardinals with initial ordinals. As usual, $\fin Y$ and $\ct Y$ denote the sets of all finite and all countable subsets of $Y$, respectively. Countable includes finite. 

A space $X$ has \emph{property D} if for every increasing sequence $\langle U_m\rangle_{m\in\omega}$ of open sets with $\bigcup_m U_m=X$ there are closed sets $Z_m\subseteq U_m$ with $\bigcup_m Z_m=X$. Taking complements in \cite[Theorem~2, (a), (d)]{D}, we obtain the following result of Dowker.

\begin{criterion}\label{criterion}
A normal space $X$ is countably paracompact if and only if it has property D.
\end{criterion}

\section{The construction of \texorpdfstring{$X$}{X}}\label{sec:space}

The points of $X$ are the members of $\cc\times\omega$. We shall use $W_n$ for the union of the first $n$ rows, $L_n$ for the $n$th row and $C_\beta$ for the $\beta$th column. Thus
$$
 X=\cc\times\omega,\qquad W_n=\cc\times n,\qquad
 L_n=\cc\times\{n\},\qquad C_\beta=\{\beta\}\times\omega.
$$
Let $\pi:X\to\cc$ be the projection. For $x=\langle\alpha,n\rangle$ and $K\in\fin{\cc}$ set
$$
 W_K(x)=\{x\}\cup(W_n\setminus\pi^{-1}(K)),\qquad
 \mathcal B_0=\{W_K(x):x\in X,\ K\in\fin{\cc}\}.
$$
The topology generated by $\mathcal B_0$ as a subbase is $T_1$, since we can leave out any given column below $x$. Also $W_n$ and $W_n\cup\{x\}$ are open for every $x\in L_n$.

We are going to add two kinds of sets to this subbase. We shall separate relatively closed discrete collections in open subspaces and give open collections locally countable open refinements.
We modify the definitions of \cite[\S1]{B01} as follows. We call
$$
 S=\langle O,\langle F^\rho\rangle_{\rho<\cc}\rangle
$$
a \emph{Type I sequence} if $O\subseteq X$ and the $F^\rho$ are pairwise disjoint subsets of $X$. We shall only have to expand $F^\rho\cap O$ in $O$. A \emph{Type II sequence} is a sequence $S=\langle U^\rho\rangle_{\rho<\cc}$ of subsets of $X$.

If $A\subseteq X$, let
$$
 S\rest A=
 \begin{cases}
 \langle O\cap A,\langle F^\rho\cap A\rangle_{\rho\in\pi(A)}\rangle
       &\text{Type I},\\
 \langle U^\rho\cap A\rangle_{\rho\in\pi(A)}
       &\text{Type II}.
 \end{cases}
$$
Let $\mathcal S\rest A$ denote the set of all such restrictions, keeping the two types distinct. Put $\VV=\cc\times\ct{\cc}\times\ct{\cc}$.

\begin{definition}\label{control}
$\langle A,\mathcal R,u\rangle$ is a \emph{control triple} if the following conditions hold.
\begin{enumerate}[label=\textup{(C$_{\arabic*}$)},leftmargin=3.1em,itemsep=0pt]
\item $A\in\ct X$.
\item $\mathcal R\in\ct{\mathcal S\rest A}$.
\item $u$ is a function with domain $\mathcal R$ and $u(s)\in\VV^\omega$ for every $s\in \mathcal R$.
\end{enumerate}
\end{definition}

Let $\langle A_\beta,\mathcal R_\beta,u_\beta\rangle_{\beta<\cc}$ list the control triples, each $\cc$ times. This is possible since $|\mathcal S\rest A|\le\cc$ for countable $A$ and $\cc^{\aleph_0}=\cc$. List all Type I and Type II sequences as $\langle S_\xi\rangle_{\xi<\kappa}$, each $\kappa$ times, where $\kappa=2^\cc$.
For $x=\langle\beta,j\rangle$ put
$$
 w_\xi(x)=u_\beta(S_\xi\rest A_\beta)(j)
 \quad\text{if}\quad S_\xi\rest A_\beta\in \mathcal R_\beta.
$$
Otherwise use a fixed member of $\VV$ for $w_\xi(x)$.

The following observation explains our use of control triples. Let $J\in\ct\kappa$, let the $S_\xi$, $\xi\in J$, be distinct, and let $v_\xi\in\VV^\omega$ for $\xi\in J$. Then, given $Z\in\ct{\cc}$, there is a $\beta\in\cc\setminus Z$ such that
\begin{equation}\label{prog}
 w_\xi(\beta,j)=v_\xi(j)\qquad(\xi\in J,\ j\in\omega).
\end{equation}
Indeed, choose a countable $A\subseteq X$ so that the $S_\xi\rest A$ are distinct. For each pair of the same type put in $A$ a point at which the two sequences differ and, if the difference is at the index $\rho$, put $\langle\rho,0\rangle$ in $A$ as well. Now set
$$
 \mathcal R=\{S_\xi\rest A:\xi\in J\},\qquad
 u(S_\xi\rest A)=v_\xi\qquad(\xi\in J)
$$
and take an occurrence of $\langle A,\mathcal R,u\rangle$ outside $Z$.

We shall construct an increasing sequence $\langle\mathcal B_\tau\rangle_{\tau<\kappa}$ of subbases. A set open in the topology generated by $\mathcal B_\tau$ will be called \emph{$\tau$-open}. We have already defined $\mathcal B_0$. If $\tau$ is a nonzero limit ordinal, let
$$
 \mathcal B_\tau=\bigcup_{\xi<\tau}\mathcal B_\xi.
$$
Suppose $\tau=\xi+1$. Write $w_\xi(x)=(d,R,A)$ for the point $x$ under consideration.

\emph{Case 1.} Suppose $S_\xi=\langle O_\xi,\langle F_\xi^\rho\rangle_{\rho<\cc}\rangle$ is of Type I, that
$$
 O_\xi,\qquad E_\xi^\rho=O_\xi\setminus\bigcup_{\sigma\ne\rho}F_\xi^\sigma
 \quad(\rho<\cc)
$$
are $\xi$-open and that $\xi$ is the first occurrence of this sequence for which these conditions hold. Put $F_\xi=\bigcup_{\rho<\cc}F_\xi^\rho$. We are going to put each point of $O_\xi$ into precisely one $B_\xi^\rho$.

\emph{Subcase 1.1.} If $x\in F_\xi$, let $f_\xi(x)$ be the unique $\rho$ with $x\in F_\xi^\rho$.

\emph{Subcase 1.2.} If $x\notin F_\xi$, let $f_\xi(x)=d$.

Now set
$$
 B_\xi^\rho=\{x\in O_\xi:f_\xi(x)=\rho\},\qquad
 \mathcal B_\tau=\mathcal B_{\xi+1}=\mathcal B_\xi\cup\{B_\xi^\rho:\rho<\cc\}.
$$
Here and below we use Kurosaki's notation $f_\xi(x)$ for the color of $x$ \cite[\S2]{K22}.

\emph{Case 2.} Suppose $S_\xi=\langle U_\xi^\rho\rangle_{\rho<\cc}$ is of Type II, each $U_\xi^\rho$ is $\xi$-open and this is the first such occurrence of the sequence. Put
$$
 O_\xi=\bigcup_{\rho<\cc}U_\xi^\rho,\qquad J_\xi(x)=\{\rho<\cc:x\in U_\xi^\rho\}.
$$
For each $x\in O_\xi$ we have to decide which of the sets $V_\xi^\rho$ will contain $x$, and which of them a neighborhood of $x$ may meet.

\emph{Subcase 2.1.} If $\varnothing\ne R\subseteq A\cap J_\xi(x)$, set $(R_\xi(x),A_\xi(x))=(R,A)$.

\emph{Subcase 2.2.} Otherwise pick a $\rho\in J_\xi(x)$ and set $R_\xi(x)=A_\xi(x)=\{\rho\}$.

For $x\notin O_\xi$ put $(R_\xi(x),A_\xi(x))=(\varnothing,A)$. Now let
$$
 \begin{aligned}
 V_\xi^\rho&=\{y\in X:\rho\in R_\xi(y)\} &&(\rho<\cc),\\
 N_{\xi,x}&=\{y\in O_\xi:A_\xi(y)\subseteq A_\xi(x)\} &&(x\in O_\xi)
 \end{aligned}
$$
and set
$$
 \mathcal B_\tau=\mathcal B_{\xi+1}=\mathcal B_\xi\cup
 \{V_\xi^\rho:\rho<\cc\}\cup\{N_{\xi,x}:x\in O_\xi\}.
$$
Note that $V_\xi^\rho\subseteq U_\xi^\rho$, $\bigcup_{\rho<\cc}V_\xi^\rho=O_\xi$ and
\begin{equation}\label{local}
 N_{\xi,x}\cap V_\xi^\rho\ne\varnothing\quad\Longrightarrow\quad \rho\in A_\xi(x).
\end{equation}
Indeed, if $y$ belongs to the intersection, then $\rho\in R_\xi(y)\subseteq A_\xi(y)\subseteq A_\xi(x)$.

\emph{Case 3.} If neither of the preceding cases holds, put $\mathcal B_\tau=\mathcal B_{\xi+1}=\mathcal B_\xi$.

Give $X$ the topology generated by $\mathcal B=\bigcup_{\tau<\kappa}\mathcal B_\tau$ as a subbase. Let $H_i$ be the set of all $\xi$ for which Case $i$ holds $(i=1,2)$, and put $H=H_1\cup H_2$. Notice that the $S_\xi$, $\xi\in H$, are distinct.

It will be convenient to have $f_\xi,R_\xi,A_\xi$ defined for both types of sequences. For $\xi\in H_1$ put $U_\xi^\rho=O_\xi$ for all $\rho$ and use the rule of Case~2. For $\xi\in H_2$ put $F_\xi^\rho=\varnothing$, $E_\xi^\rho=O_\xi$ for all $\rho$ and use the rule of Case~1, so that $f_\xi(x)=d$. In this case $B_\xi^\rho$ will simply denote $\{x\in O_\xi:f_\xi(x)=\rho\}$. No more sets are added to $\mathcal B$.

Thus for $\xi\in H$ and $x\in X$ we have
\begin{equation}\label{valid}
 \begin{gathered}
 x\in F_\xi^\rho\ \Longrightarrow\ f_\xi(x)=\rho,\qquad
 R_\xi(x)\subseteq A_\xi(x),\\
 x\in O_\xi\ \Longrightarrow\ R_\xi(x)\ne\varnothing,\qquad
 \rho\in R_\xi(x)\ \Longrightarrow\ x\in U_\xi^\rho.
 \end{gathered}
\end{equation}
Moreover, if these conditions hold with $d,R,A$ in place of $f_\xi(x),R_\xi(x),A_\xi(x)$, respectively, then
\begin{equation}\label{use}
 (f_\xi(x),R_\xi(x),A_\xi(x))=w_\xi(x).
\end{equation}

\section{\texorpdfstring{$X$}{X} is hereditarily collectionwise normal, hereditarily para-Lindel\"of and hereditarily screenable}\label{sec:positive}

\begin{proposition}\label{positive}
$X$ is hereditarily collectionwise normal and hereditarily para-Lindel\"of.
\end{proposition}

\begin{proof}
Let $O$ be an open subspace of $X$ and $\mathcal F$ a discrete collection of relatively closed sets in $O$. List the nonempty members of $\mathcal F$ once each, adding the empty set as often as necessary to obtain a sequence $\langle F^\rho\rangle_{\rho<\cc}$. This can be done since $|O|\le\cc$.

Every subcollection has relatively closed union. Hence $O$ and all the sets $O\setminus\bigcup_{\sigma\ne\rho}F^\sigma$ are open. The openness of these sets is witnessed by at most $\cc$ subbasic sets. Indeed, at each point of each set take a finite intersection of members of $\mathcal B$ witnessing openness. Since $\operatorname{cf}(2^\cc)>\cc$, all the sets in question are $\tau$-open for some $\tau<\kappa$.
As $\langle O,\langle F^\rho\rangle_{\rho<\cc}\rangle$ occurs $\kappa$ times, there is a unique $\xi\in H_1$ with $S_\xi=\langle O,\langle F^\rho\rangle_{\rho<\cc}\rangle$. The $B_\xi^\rho$ form a disjoint open cover of $O$ and $F^\rho\subseteq B_\xi^\rho$. In particular the expansion is discrete and clopen in $O$. Give any omitted empty members empty expansions.

Now let $\langle F_i\rangle_{i\in I'}$ be a discrete collection of closed sets in an arbitrary subspace $Y$. Let $O$ be the union of all open subsets of $X$ meeting at most one $F_i$. Then $Y\subseteq O$ and $\langle\overline{F_i}^{\,O}\rangle_{i\in I'}$ is discrete in $O$, since an open set meeting a closure meets the set itself. Restrict the expansion in $O$ to $Y$.

To prove hereditary para-Lindel\"ofness let $\mathcal U$ be an open cover of $Y\subseteq X$. We may assume $Y\ne\varnothing$. Choosing a member of $\mathcal U$ at each point and allowing repetitions, take open subsets $U^\rho$ of $X$ with $Y\subseteq\bigcup_\rho U^\rho$ and $U^\rho\cap Y\in\mathcal U$ for $\rho<\cc$.
As before, there is a unique $\xi\in H_2$ with $S_\xi=\langle U^\rho\rangle_{\rho<\cc}$. By \eqref{local} and the countability of $A_\xi(x)$, $\langle V_\xi^\rho\cap Y\rangle_{\rho<\cc}$ is a locally countable open refinement of $\mathcal U$.
\end{proof}

\begin{proposition}\label{screen}
$X$ is $\sigma$-relatively discrete and hereditarily screenable.
\end{proposition}

\begin{proof}
Each row $L_n$ is closed and discrete in the open subspace $W_{n+1}$. By Proposition~\ref{positive}, expand its singletons to pairwise disjoint open sets $G_x$, $x\in L_n$, in $W_{n+1}$. Given an open cover $\mathcal U$ of $Y\subseteq X$, choose $U_x\in\mathcal U$ containing $x$ for every $x\in Y$. Then
$$
 \bigcup_{n\in\omega}\{G_x\cap U_x:x\in Y\cap L_n\}
$$
is the desired refinement.
\end{proof}

\section{Complete neighborhoods}\label{sec:complete}

Let $x\in X$. Following \cite[\S3]{B01}, call a finite function $t$ \emph{compatible with $x$} if $\dom t\subseteq H$ and
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\xi\in\dom t\cap H_1$ implies $x\in O_\xi$ and $t(\xi)=f_\xi(x)$,
\item $\xi\in\dom t\cap H_2$ implies $\varnothing\ne t(\xi)\in\fin{R_\xi(x)}$.
\end{enumerate}
For such a $t$ let
$$
 B_\xi^t(x)=
 \begin{cases}
 B_\xi^{t(\xi)}&(\xi\in\dom t\cap H_1),\\
 N_{\xi,x}\cap\displaystyle\bigcap_{\rho\in t(\xi)}V_\xi^\rho&(\xi\in\dom t\cap H_2).
 \end{cases}
$$
The sets
$$
 V_{t,K}(x)=W_K(x)\cap\bigcap_{\xi\in\dom t}B_\xi^t(x)
 \qquad(K\in\fin{\cc})
$$
form an open neighborhood base at $x$. In fact, if we require $\dom t\subseteq\tau$, we get a base at $x$ for the $\tau$-open neighborhoods. To see this note that $x\in W_P(z)$ implies $W_P(x)\subseteq W_P(z)$, and $x\in N_{\xi,z}$ implies $N_{\xi,x}\subseteq N_{\xi,z}$. If only sets of the latter kind occur at $\xi$ in a finite intersection, take for $t(\xi)$ any singleton in $R_\xi(x)$.

For $\xi\in H_1$ and $x\in O_\xi$ put $O_\xi(x)=E_\xi^{f_\xi(x)}$. For $t$ compatible with $x$ let
$$
 U_\xi^t(x)=
 \begin{cases}
 O_\xi(x)&(\xi\in\dom t\cap H_1),\\
 \displaystyle\bigcap_{\rho\in t(\xi)}U_\xi^\rho&(\xi\in\dom t\cap H_2).
 \end{cases}
$$
Note that $U_\xi^t(x)$ is a $\xi$-open neighborhood of $x$.

\begin{definition}\label{completeDef}
A basic neighborhood $V_{t,K}(x)$ is \emph{complete} in this representation if
\begin{equation}\label{complete}
 V_{t\rest\xi,K}(x)\subseteq U_\xi^t(x)\qquad(\xi\in\dom t).
\end{equation}
\end{definition}

\begin{completeness}\label{completion}
Every $x\in X$ has a neighborhood base consisting of complete neighborhoods. Moreover, if $p\in\fin H$, we can choose a complete $V_{t,K}(x)$ with
$$
 \{\xi\in p:x\in O_\xi\}\subseteq\dom t\subseteq\down p,
 \qquad \down p=\{\eta:\exists\xi\in p\ (\eta\le\xi)\}.
$$
\end{completeness}

\begin{proof}
If $V_{t,K}(x)$ is incomplete, let $\xi(t,K)$ be the largest $\xi$ at which \eqref{complete} fails.

\emph{Claim.} There are $t',K'$ with $V_{t',K'}(x)\subseteq V_{t,K}(x)$ such that $V_{t',K'}(x)$ is complete or $\xi(t',K')<\xi(t,K)$. Furthermore, all the new members of $\dom t'$ are less than $\xi(t,K)$.

To see this, let $\eta=\xi(t,K)$. Choose $t'',K''$ with $\dom t''\subseteq\eta$ and
$$
 x\in V_{t'',K''}(x)\subseteq U_\eta^t(x).
$$
Put $K'=K\cup K''$ and $\dom t'=\dom t\cup\dom t''$. On the common domain take the common value on $H_1$ and the union of the two values on $H_2$. Elsewhere take the one value defined. Then
$$
 \begin{aligned}
 V_{t'\rest\eta,K'}(x)&\subseteq V_{t'',K''}(x)\subseteq U_\eta^t(x)=U_\eta^{t'}(x),\\
 V_{t'\rest\xi,K'}(x)&\subseteq V_{t\rest\xi,K}(x)\subseteq U_\xi^t(x)=U_\xi^{t'}(x)
 \quad(\eta<\xi\in\dom t').
 \end{aligned}
$$
This proves the claim. Since the ordinals are well ordered, we are through after finitely many steps. For the last assertion start with $\dom t=\{\xi\in p:x\in O_\xi\}$, taking singletons on $H_2$, and $K=\varnothing$.
\end{proof}

For each $x,p$ fix such a $V_{t,K}(x)$. Write $s=\dom t$ and let
$$
 a(\xi)=
 \begin{cases}
 \{\min R_\xi(x)\}&(\xi\in s\cap H_1),\\
 t(\xi)&(\xi\in s\cap H_2),\\
 \varnothing&(\xi\notin s).
 \end{cases}
$$
The choice of the singleton on $H_1$ is immaterial. For $\xi\in s$ we have
\begin{equation}\label{uniform}
 \varnothing\ne a(\xi)\in\fin{R_\xi(x)},\qquad
 U_\xi^t(x)=E_\xi^{f_\xi(x)}\cap\bigcap_{\rho\in a(\xi)}U_\xi^\rho.
\end{equation}

\section{Homogeneity and reflection}\label{sec:reflect}

For $\xi\in H$ we shall say that $\beta$ is \emph{$\xi$-homogeneous} if there is a $\gamma<\cc$ such that $C_\beta\subseteq B_\xi^\gamma$. We shall use this terminology only when $O_\xi=X$.

As in \cite[\S\S3--4]{B03}, we first prove the following lemma.

\begin{mainlemma}\label{column}
If $G\in\ct H$ and $O_\xi=X$ for every $\xi\in G$, then some $\beta<\cc$ is $\xi$-homogeneous for every $\xi\in G$.
\end{mainlemma}

If a point $y$ belongs to several complete neighborhoods $V_{t_n,K_n}(x_n)$ and $\xi\in H_2$ occurs in all of them, then
$$
 \bigcup_n t_n(\xi)\subseteq R_\xi(y)\subseteq A_\xi(y)
 \subseteq\bigcap_n A_\xi(x_n).
$$
We shall put a fixed countable set $I_\xi$ between the union and the intersection. Compare the reflection arguments in \cite[\S4]{B01}, \cite[\S5]{K22} and \cite{OY}. The order of the choices in the proof of Reflection Lemma~\ref{row} and the simultaneous selection for all $n$ are similar to those in \cite[Definition~3.3, Lemmas~3.4 and~3.5]{Li}, where countable closed pairs are used instead of elementary submodels.

For $m<\omega$, $p\in\fin H$ and $z<\cc$ use the complete neighborhood fixed in Section~3 for $x=\langle z,m+1\rangle$ and $p$. With $s,a,K$ as there put
$$
 \Omega=H\sqcup(H\times\cc),\qquad
 \lambda_{m,p}(z)=s\sqcup\{(\xi,f_\xi(x)):\xi\in s\}.
$$
We identify the two summands with their images in $\Omega$.

Fix $G$ as in Lemma~\ref{column}. As usual, $H(\chi)$ denotes the set of all sets whose transitive closure has cardinality less than $\chi$. For a sufficiently large regular $\chi$ take a countable $M\prec H(\chi)$ containing $G$ and all the data of the construction, including the choice of complete neighborhoods. Put $S=M\cap H$. Thus $G\subseteq S$. For $\xi\in S\cup\{\kappa\}$ choose successively countable $M_\xi\prec H(\chi)$ such that
$$
 M,\ \langle M_\eta:\eta\in S\cap\xi\rangle\in M_\xi,
 \qquad I_\xi=M_\xi\cap\cc.
$$
We use the facts that a countable set belonging to such a model is a subset of it and that every finite subset of the model belongs to it. In particular $M\subseteq M_\eta\subseteq M_\xi$ for $\eta\in S\cap\xi$.

\begin{reflection}\label{row}
Let $\delta\in S\cup\{\kappa\}$. For each $n<\omega$ let $m_n<\omega$, $p_n\in\fin S$, $J_n\in\fin{(S\cap\delta)}$ and $z_n^0<\cc$. Write $\lambda_n=\lambda_{m_n,p_n}$ and write $a_{n,z}$ for $a$ at $x_{n,z}=\langle z,m_n+1\rangle$ with $p=p_n$. Suppose
\begin{equation}\label{joint}
 a_{n,z}(\xi)\subseteq I_\xi\subseteq A_\xi(x_{n,z})
 \qquad(\xi\in J_n)
\end{equation}
holds for $z=z_n^0$. Then there are $z_n\in I_\delta$ satisfying \eqref{joint} for $z=z_n$ such that
\begin{equation}\label{trace}
 \lambda_n(z_n)\cap M=\lambda_n(z_n^0)\cap M,\qquad
 \lambda_n(z_n)\cap\lambda_k(z_k)\subseteq M\quad(n\ne k).
\end{equation}
\end{reflection}

\begin{proof}
First fix $n$ and suppress it. Write $J=\{\xi_1<\cdots<\xi_l\}$, $Q_0=\lambda(z^0)\cap M$ and $Z=\Omega\cup\cc$. Consider the following finite sequence of choices, starting with $Q_0$.

For $i=0,\ldots,l$, given any $P_i\in\ct Z$, choose $Q_{i+1}\in\fin\Omega$ and, if $i<l$, $u_{i+1}\in\fin{\cc}$. At $i=l$ choose $z<\cc$ instead of $u_{l+1}$. We require
\begin{equation}\label{choices}
 \begin{aligned}
 Q_i&\subseteq Q_{i+1},\qquad Q_{i+1}\cap P_i\subseteq Q_i &&(0\le i\le l),\\
 Q_{l+1}&=\lambda(z),\\
 u_i&=a_z(\xi_i),\qquad P_i\cap\cc\subseteq A_{\xi_i}(x_z) &&(1\le i\le l).
 \end{aligned}
\end{equation}
Each choice must be made before the next $P_i$ is given.

To see that this is possible put $N_0=M$, $N_i=M_{\xi_i}$ for $1\le i\le l$. Use temporarily
$$
 Q_i=\lambda(z^0)\cap N_i,\qquad u_i=a_{z^0}(\xi_i)\quad(1\le i\le l).
$$
By \eqref{joint} these finite sets belong to $N_i$. We prove by backward induction on $i$ that for any $P_j\in N_j\cap\ct Z$ $(j<i)$ the choices from $P_i$ on are possible with this initial segment. The remaining statement involves only $m,p,J$, the fixed functions, $Q_0$ and the earlier choices. Neither $z^0$ nor the sets $I_{\xi_j}$ occur as parameters. Thus if the statement fails, by elementarity a $P_i$ witnessing failure can be taken in $N_i$. Then $P_i\subseteq N_i$. If $i<l$, the indicated $Q_{i+1},u_{i+1}$ work by the induction hypothesis. If $i=l$, take $z=z^0$, $Q_{l+1}=\lambda(z^0)$ and use \eqref{joint}. Either case gives a contradiction. Taking $i=0$ proves the assertion.

We now make the choices for all $n$. Order the pairs $(\nu,n)$ with $\nu\in J_n\cup\{\delta\}$ lexicographically. At $(\nu,n)$ let $i=|J_n\cap\nu|$. This is the step at which we choose $Q_{i+1}$ for $n$, denoted by $Q(\nu,n)$. Take
$$
 P_i=Z\cap\left(M\cup\bigcup_{\eta\in S\cap\nu}M_\eta
                 \cup\bigcup_{k<n,\,\nu\in J_k\cup\{\delta\}}Q(\nu,k)\right).
$$
This countable set belongs to $M_\nu$, as do the earlier choices for $n$. Indeed the sequence of earlier models is in $M_\nu$ and the last union is finite. By elementarity make the present choice in $M_\nu$ so that the remaining choices are possible. Thus $u_{i+1}\subseteq I_\nu$ if $\nu\in J_n$, and $z_n\in I_\delta$ if $\nu=\delta$. At the next step for the same $n$, $P_{i+1}$ contains $I_\nu$ if $\nu\in J_n$. This gives \eqref{joint} by \eqref{choices}.

Finally, $P_i$ contains $M\cap\Omega$ and all earlier $Q(\eta,k)$, since $Q(\eta,k)$ is a finite subset of $M_\eta$. Thus $Q_{i+1}\setminus Q_i$ misses $M$ and every earlier such set. This proves \eqref{trace}, also when $J_n=\varnothing$.
\end{proof}

\section{Proof of Homogeneity Lemma \ref{column}}\label{sec:hom}

For $D\subseteq S$ and $c:D\to M\cap\cc$ let $A(D,c)$ be the set of all $\beta<\cc$ such that, for every $\xi\in D$,
\begin{equation}\label{bounds}
 C_\beta\subseteq B_\xi^{c(\xi)},\qquad
 \bigcup_{j<\omega}R_\xi(\beta,j)\subseteq I_\xi
 \subseteq\bigcap_{j<\omega}A_\xi(\beta,j).
\end{equation}
For $E\subseteq D$ write $A(E,c)$ for $A(E,c\rest E)$. Put
$$
 \Gamma_\eta=\{\beta<\cc:|C_\beta\cap O_\eta|=\aleph_0\}
 \qquad(\eta\in S).
$$

\begin{lemma}\label{copy}
Let $\delta\in S\cup\{\kappa\}$, $L\subseteq S\cap\delta$ and $c:L\to M\cap\cc$. Suppose
\begin{equation}\label{skip}
 \begin{aligned}
 A(L\cap(\xi+1),c)&\ne\varnothing &&(\xi\in L),\\
 A(L\cap\eta,c)\cap\Gamma_\eta&=\varnothing &&(\eta\in(S\cap\delta)\setminus L).
 \end{aligned}
\end{equation}
Then $A(L,c)\ne\varnothing$. Moreover, if $\delta\in S$ and $A(L,c)\cap\Gamma_\delta\ne\varnothing$, then $c$ extends to $e:L\cup\{\delta\}\to M\cap\cc$ with $A(L\cup\{\delta\},e)\ne\varnothing$.
\end{lemma}

\begin{proof}
Put $D=L$ for the first assertion and $D=L\cup\{\delta\}$ for the second. We may assume $D\ne\varnothing$. Write $D=\bigcup_n p_n$ with $\varnothing\ne p_n\subseteq p_{n+1}$ and $p_n$ finite. In the second case take $\delta\in p_0$.

Choose $z_n^0$ and $m_n\ge n$ successively. Put $E_n=L\cap\down{p_n}$. In the first case take $z_n^0\in A(E_n,c)$ by \eqref{skip} with $\xi=\max p_n$. In the second take $z_n^0\in A(L,c)\cap\Gamma_\delta$. In either case infinitely many points of $C_{z_n^0}$ belong to all $O_\xi$, $\xi\in p_n$.

Write $s_k^0$ for $s$ at $x_k^0=\langle z_k^0,m_k+1\rangle$ with $p=p_k$. Put
$$
 T_n=\left(\bigcup_{k<n}s_k^0\right)\cap(S\setminus D)\cap\down{p_n}.
$$
If $\eta\in T_n$, then $\eta<\max p_n\le\delta$ and $L\cap\eta\subseteq E_n$. Thus $z_n^0\notin\Gamma_\eta$ by \eqref{skip}. Since $T_n$ is finite, choose $m_n\ge n$ so that
$$
 x_n^0\in\bigcap_{\xi\in p_n}O_\xi\setminus\bigcup_{\eta\in T_n}O_\eta.
$$
Hence $p_n\subseteq s_n^0\subseteq\down{p_n}$ and $s_n^0\cap T_n=\varnothing$.

Apply Reflection Lemma~\ref{row} with $J_n=s_n^0\cap L\subseteq E_n$. Its hypothesis follows from \eqref{uniform} and \eqref{bounds}. Put $x_n=\langle z_n,m_n+1\rangle$ and let $V_{t_n,K_n}(x_n)$ be the complete neighborhood for $p_n$, with data $s_n,a_n,K_n$. By \eqref{trace}, $s_n\cap S=s_n^0\cap S$ and
\begin{equation}\label{sample}
 \begin{aligned}
 p_n&\subseteq s_n\subseteq\down{p_n},\qquad s_n\cap s_k\subseteq D &&(n\ne k),\\
 f_\xi(x_n)&=c(\xi),\qquad a_n(\xi)\subseteq I_\xi\subseteq A_\xi(x_n)
 &&(\xi\in s_n\cap L).
 \end{aligned}
\end{equation}
Indeed, a member of $s_n\cap s_k$ belongs to $S$ and cannot be in $T_n$ for $k<n$. Also $(\xi,c(\xi))\in M$ for $\xi\in L$, so the colors are preserved. In the second case $a_n(\delta)\subseteq I_\delta$ since $z_n\in M_\delta$ and $a_n(\delta)$ is finite.

Put $D^*=\bigcup_n s_n$. For $\xi\in D$ let $e(\xi)$ be the eventual value of $f_\xi(x_n)$ if it exists, and $0$ otherwise. If the eventual value is $i$, then $(\xi,i)\in\lambda_n(z_n)$ for all sufficiently large $n$, whence $(\xi,i)\in M$ by \eqref{trace}. By \eqref{sample}, $e\rest L=c$. For $\xi\in D^*\setminus D$ put $e(\xi)=f_\xi(x_n)$ for the unique $n$ with $\xi\in s_n$.

By \eqref{prog} take $\beta\notin\bigcup_n K_n$ such that, for $\xi\in D^*$ and $j<\omega$,
\begin{equation}\label{instruction}
 \begin{aligned}
 w_\xi(\beta,j)&=(e(\xi),R'_j(\xi),A'(\xi)),\\
 R'_j(\xi)&=\bigcup_{n\ge j}a_n(\xi),\qquad
 A'(\xi)=\begin{cases}
 I_\xi&\xi\in D,\\
 \bigcup_n a_n(\xi)&\xi\notin D.
 \end{cases}
 \end{aligned}
\end{equation}
Put $y_j=\langle\beta,j\rangle$ and $y[n]=\{y_j:j\le n\}$. By induction on $\xi\in D^*$ we show that
$$
 (f_\xi(y_j),R_\xi(y_j),A_\xi(y_j))=w_\xi(y_j)
 \qquad(\xi\in s_n,\ j\le n).
$$
Fix $n$ with $\xi\in s_n$. Since $n\le m_n$, $y[n]\subseteq W_{K_n}(x_n)$. If $\eta\in s_n\cap\xi$, then $\eta<\max p_n\le\delta$. Hence $\eta\in L$ or $\eta\notin D$. In either case, by \eqref{sample} and \eqref{instruction}, for $j\le n$ we have
$$
 e(\eta)=f_\eta(x_n),\qquad
 \varnothing\ne a_n(\eta)\subseteq R'_j(\eta),\qquad
 A'(\eta)\subseteq A_\eta(x_n).
$$
By induction $y_j\in O_\eta$ since $R_\eta(y_j)\ne\varnothing$. For $\eta\in H_1$ the colors agree. For $\eta\in H_2$ we have $t_n(\eta)\subseteq R_\eta(y_j)$ and $y_j\in N_{\eta,x_n}$. Thus $y[n]\subseteq B_\eta^{t_n}(x_n)$ in both cases. Completeness and \eqref{uniform} give
$$
 y[n]\subseteq V_{t_n\rest\xi,K_n}(x_n)
 \subseteq E_\xi^{f_\xi(x_n)}\cap\bigcap_{\rho\in a_n(\xi)}U_\xi^\rho.
$$
For fixed $j$ apply this to all $n\ge j$ with $\xi\in s_n$, assuming there is at least one. Then
$$
 \varnothing\ne R'_j(\xi)\subseteq A'(\xi),\qquad
 y_j\in\bigcap_{\rho\in R'_j(\xi)}U_\xi^\rho.
$$
If $y_j\in F_\xi^\rho$, then $f_\xi(x_n)=\rho$ for all such $n$. These include all sufficiently large $n$ if $\xi\in D$, and otherwise there is just one. Thus $e(\xi)=\rho$. Now \eqref{valid} and \eqref{use} complete the induction.

For $\xi\in D$ the equality holds for all $j$, since $\xi\in s_n$ eventually. Thus $C_\beta\subseteq B_\xi^{e(\xi)}$ and by \eqref{instruction}, $\bigcup_j R_\xi(\beta,j)\subseteq I_\xi=\bigcap_j A_\xi(\beta,j)$. Hence $\beta\in A(D,e\rest D)$.
\end{proof}

\begin{proof}[Proof of Homogeneity Lemma~\ref{column}]
Choose $D\subseteq S$ and $c:D\to M\cap\cc$ recursively. At $\delta\in S$ put $L=D\cap\delta$. Include $\delta$ in $D$ if and only if $A(L,c)\cap\Gamma_\delta\ne\varnothing$. In that case choose $c(\delta)$ by Lemma~\ref{copy} so that $A(L\cup\{\delta\},c)\ne\varnothing$. Thus \eqref{skip} holds at each step. For $\delta\in G$ we have $\Gamma_\delta=\cc$ and $A(L,c)\ne\varnothing$ by the same lemma. Hence $G\subseteq D$. Finally apply Lemma~\ref{copy} with $\delta=\kappa$, $L=D$. Any $\beta\in A(D,c)$ will do.
\end{proof}

\section{\texorpdfstring{$X$}{X} does not have property D}\label{sec:propd}
Suppose $X$ has property D. Since the $W_m$ form an increasing open cover, take closed sets $Z_m\subseteq W_m$ with $X=\bigcup_m Z_m$. As in the proof of Proposition~\ref{positive}, for each $m$ take $\xi_m\in H_1$ such that
$$
 O_{\xi_m}=X,\qquad F_{\xi_m}^0=Z_m,\qquad F_{\xi_m}^1=X\setminus W_m,\qquad
 F_{\xi_m}^\rho=\varnothing\quad(2\le\rho<\cc).
$$
By Lemma~\ref{column} take $\beta$ which is $\xi_m$-homogeneous for every $m$. Since $\langle\beta,m\rangle\in B_{\xi_m}^1$,
$$
 C_\beta\subseteq B_{\xi_m}^1\subseteq X\setminus Z_m\qquad(m<\omega),
$$
contrary to $X=\bigcup_m Z_m$. The Main Theorem now follows from Dowker's theorem and Propositions~\ref{positive} and~\ref{screen}.

\section{Conclusion}\label{sec:final}

We conclude by giving the answers supplied by the Main Theorem to the following problems.

\begin{question}[{\cite[\S7, Question~1]{B01}}]
Is there a collectionwise normal para-Lindel\"of Dowker space?
\end{question}

\begin{proof}[Answer]
Yes. The Main Theorem gives such a space of cardinality $\cc$ in $\mathsf{ZFC}$. Since it is not paracompact, the answer to Problem~1 is no.
\end{proof}

\begin{question}[{\cite[\S7, Problems~5 and~8]{NyS}}]
\begin{enumerate}
\item Is there a collectionwise normal screenable nonparacompact space in $\mathsf{ZFC}$?
\item Is there a screenable hereditarily normal Dowker space? Can it be $\sigma$-relatively discrete?
\end{enumerate}
\end{question}

\begin{proof}[Answer]
Yes to all three questions. The space $X$ of the Main Theorem is a hereditarily collectionwise normal, $\sigma$-relatively discrete, screenable Dowker space.
\end{proof}

Rudin \cite{Ru83} constructed a collectionwise normal screenable Dowker space under $\Diamond^{++}$. The question whether there is such a space in $\mathsf{ZFC}$ was also raised by Burke \cite[\S1]{Bu}.

Watson \cite[\S8, Problem~53]{W} asked whether the existence of a normal screenable nonparacompact space implies the existence of such a space which is collectionwise normal. By (i) the answer is yes.

\begin{question}[{\cite[\S6.2, Question~4, first part]{Navy} and \cite[\S7, Problem~43]{W}}]
\begin{enumerate}
\item Is there a normal screenable para-Lindel\"of space which is not paracompact?
\item Is every normal screenable para-Lindel\"of space paracompact?
\end{enumerate}
\end{question}

\begin{proof}[Answer]
The answer to (i) is yes and to (ii) no. By the Main Theorem, $X$ is a screenable para-Lindel\"of Dowker space. In particular, $X$ is normal and is not even countably paracompact.
\end{proof}

\subsection*{Further problems}
We close with two problems for further study.

\begin{problem}[{\cite[\S7, Question~3]{B01}}]\label{firstcountable}
Is there a meta-Lindel\"of, collectionwise normal and first countable Dowker space?
\end{problem}

\begin{problem}\label{alephone}
Does there exist a collectionwise normal, para-Lindel\"of, screenable Dowker space of cardinality $\aleph_1$ in $\mathsf{ZFC}$?
\end{problem}

Under the continuum hypothesis the answer to Problem~\ref{alephone} is yes by the Main Theorem, since then $\cc=\aleph_1$.

\subsection*{Lean formalization}
The Main Theorem and Proposition~\ref{lower} have also been formalized in Lean~4.22.0 with Mathlib. In Section~\ref{sec:reflect} the formal proof uses countable sets closed under the Skolem functions needed for \eqref{choices} in place of elementary submodels and makes the choices one row at a time. The code is included in the ancillary files. The proofs given in this paper do not depend on the formalization.

\subsection*{Use of AI}
OpenAI's GPT-6.3 Astra and Claude Opus 5.6 were used for the literature search, the proofs, the preparation of the manuscript and the Lean formalization.

\appendix
\section{Comparison with Li's space}\label{app:li}

The space of Li \cite[Theorem~1.1]{Li} admits a continuous one-to-one mapping into the real line. The following shows how our space differs from Li's.

\begin{proposition}\label{lower}
If $G$ is a $G_\delta$ set containing $x=\langle\alpha,k\rangle$, then for each $j<k$ and $Z\in\ct{\cc}$ some $\beta\in\cc\setminus Z$ satisfies $\langle\beta,j\rangle\in G$.
Thus the $G_\delta$ points of $X$ are precisely the points of $L_0$, and there is no continuous one-to-one mapping of $X$ into a first countable $T_1$ space.
\end{proposition}

\begin{proof}
Write $G=\bigcap_n G_n$ with $G_n$ open. At $x$ take complete neighborhoods $V_{t_n,K_n}(x)\subseteq G_n$ and write $s_n=\dom t_n$. With $a_n$ as in \eqref{uniform}, put $D=\bigcup_n s_n$, $a(\xi)=\bigcup_n a_n(\xi)$. By \eqref{prog} take $\beta\notin Z\cup\bigcup_n K_n$ with
$$
 w_\xi(\beta,j)=(f_\xi(x),a(\xi),A_\xi(x))\qquad(\xi\in D).
$$
As in the proof of Lemma~\ref{copy}, put $y=\langle\beta,j\rangle$. If the indicated values have been taken at the members of $D\cap\xi$, then for each $n$ with $\xi\in s_n$, by completeness,
$$
 y\in V_{t_n\rest\xi,K_n}(x)\subseteq
 E_\xi^{f_\xi(x)}\cap\bigcap_{\rho\in a_n(\xi)}U_\xi^\rho.
$$
Since $\varnothing\ne a(\xi)\subseteq A_\xi(x)$ for $\xi\in D$, \eqref{use} gives the same conclusion at $\xi$. Hence $y\in V_{t_n,K_n}(x)$ for every $n$.

The points of $L_0$ are isolated. For the last assertion take inverse images of singletons, which are $G_\delta$ sets in a first countable $T_1$ space (cf.~\cite[Theorem~3.2.3]{NyS}).
\end{proof}

\end{document}